\documentclass[preprint,11pt,number,sort&compress]{elsarticle}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,enumitem,tikz}
\usepackage{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\journal{Discrete Mathematics}
\hypersetup{pdftitle={The saturation number of the seven-cycle and eventual periodicity for all cycles},
  pdfauthor={Xuanyu Cao, Qiankun Liu and Chunxiang Wang},
  pdfkeywords={cycle saturation, extremal graphs, stability, eventual periodicity}}
\usetikzlibrary{calc}
\definecolor{ink}{HTML}{233D53}
\definecolor{wine}{HTML}{97352A}
\definecolor{point}{HTML}{006C71}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\DeclareMathOperator{\sat}{sat}
\DeclareMathOperator{\dist}{dist}
\newcommand{\tagg}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\cou}{\mathbf 1}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=*}
\begin{document}
\begin{frontmatter}

\title{The saturation number of the seven-cycle and eventual periodicity for all cycles}
\author[ccnu]{Xuanyu Cao}
\ead{2025112111@mails.ccnu.edu.cn}
\author[um]{Qiankun Liu}
\ead{qliu5@go.olemiss.edu}
\author[lab]{Chunxiang Wang\corref{cor}}
\ead{wcxiang@mail.ccnu.edu.cn}
\cortext[cor]{Corresponding author.}

\affiliation[ccnu]{organization={School of Mathematics and Statistics, Central China Normal University},
  addressline={152 Luoyu Road}, city={Wuhan}, postcode={430079}, country={China}}
\affiliation[um]{organization={Department of Mathematics, University of Mississippi},
  city={Oxford}, state={MS~38677}, country={USA}}
\affiliation[lab]{organization={School of Mathematics and Statistics, Hubei Key Laboratory of Mathematical Sciences, Central China Normal University},
  addressline={152 Luoyu Road}, city={Wuhan}, postcode={430079}, country={China}}

\begin{abstract}
We prove that $\sat(n,C_7)=57n/43+O(1)$ and that, for all sufficiently large $n$,
\[
 \sat(n+3,C_6)=\sat(n,C_6)+4,\qquad
 \sat(n+43,C_7)=\sat(n,C_7)+57.
\]
Together with known results, these recurrences determine the least
eventual period of the saturation number $\sat(n,C_k)$ after subtraction
of its linear term. The periods are $1,2,7,3,43$ for $k=3,4,5,6,7$,
respectively, and $k-4$ for each fixed $k\ge8$.
\end{abstract}
\end{frontmatter}
\thispagestyle{empty}

\section{Introduction}\label{sec:intro}

All graphs are finite, simple and undirected. Copies need not be induced.
For a graph $F$, we call an $F$-free graph $G$ \emph{$F$-saturated}
if adding any missing edge creates a copy of $F$. The \emph{saturation
number} $\sat(n,F)$ is the minimum number of edges in an $F$-saturated
graph of order $n$. A graph attaining this minimum is \emph{extremal}.

The constructions of Barefoot et al.~\cite{BCE} and
Gould, {\L}uczak and Schmitt~\cite{GLS} raise a natural question
for cycles. How does the excess $\sat(n,C_k)-n$ depend on $k$?
For $k\ge7$ and $n\ge2k-5$, F\"uredi and Kim~\cite[Theorem~2.1]{FK}
proved that
\[
  \frac{k+3}{k+2}\,n-1<\sat(n,C_k)
  <\frac{k-3}{k-4}\,n+\binom{k-4}{2}.
\]
They conjectured that the upper bound gives the correct leading term
for all sufficiently large $k$.
Mohammadian, Poursoltani and Tayfeh-Rezaie~\cite[Theorem~1.3]{MPT}
proved this for each fixed even $k\ge28$.

For $3\le k\le5$, the exact formulae of~\cite{EHM,Tuza,Chen} imply
that the error term is periodic for all sufficiently large orders.
For the six-cycle, Lan, Shi, Wang and Zhang~\cite{LSWZ} proved that
$\sat(n,C_6)=4n/3+O(1)$. In their construction, adding a path of
length four increases the order by three and the size by four.
We show that these increments eventually describe the minimum itself.

Kim~\cite[Problem~4]{Kim} asked whether the leading coefficient is
$(k-3)/(k-4)$ for every odd $k\ge7$. In earlier work~\cite{CLW}
we established this coefficient for all $k\ge8$ and proved that,
for each fixed $k$ in this range, the error term has least eventual
period $k-4$. The case $k=7$ is different. The construction
in~\cite[Section~5]{CLW} gives $C_7$-saturated graphs with $64t+1$
vertices and $85t$ edges for every positive integer $t$. This rules
out the proposed coefficient $4/3$ and leaves open the value of
the leading coefficient.

For a graph $G$ we write $V(G)$, $E(G)$ and $e(G)$ for its vertex set,
edge set and number of edges. All paths are simple and their lengths
are measured in edges. A \emph{support} is a neighbour of a leaf.
We write $f_k(n)=\sat(n,C_k)$.
For a forbidden cycle of length $k$, a \emph{witness} for two distinct
vertices is a path of length $k-1$ joining them. Adding the edge
between its ends completes a $k$-cycle. For $k=7$ the saturation
criterion takes the form
\begin{equation}\label{six}
 G\text{ is }C_7\text{-saturated}
 \quad\Longleftrightarrow\quad
 \forall x\ne y,\ \bigl[xy\notin E(G)\iff x,y\text{ have a witness}\bigr].
\end{equation}
An edge with a witness would already lie on a seven-cycle. The analogous
criterion holds for every $C_k$. In particular, every $C_k$-saturated
graph is connected and has diameter at most $k-1$.

\begin{theorem}\label{main}
The saturation number of the seven-cycle satisfies
\[
                 \sat(n,C_7)=\frac{57}{43}n+O(1).
\]
\end{theorem}

This coefficient is smaller than $85/64$ by
$7/2752$. Each copy of a two-terminal configuration in our construction
adds $43$ vertices and $57$ edges. The same numbers arise in the lower
bound when we count the vertices and incident edges of components
left after deleting a small set of vertices.

Our second result gives the least eventual period for every cycle.

\begin{theorem}\label{period}
For each fixed $k\ge3$, let $d_k$ and $a_k$ be as follows.
\begin{center}\normalfont
\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}ccccc@{}}
\toprule
Length $k$ & Coefficient $a_k/d_k$ & Period $d_k$ & Increment $a_k$ & Source\\
\midrule
$3$ & $1$ & $1$ & $1$ & \cite{EHM}\\
$4$ & $3/2$ & $2$ & $3$ & \cite{Tuza}\\
$5$ & $10/7$ & $7$ & $10$ & \cite{Chen}\\
$6$ & $4/3$ & $3$ & $4$ & This paper\\
$7$ & $57/43$ & $43$ & $57$ & This paper\\
$k\ge8$ & $(k-3)/(k-4)$ & $k-4$ & $k-3$ & \cite[Theorem~2]{CLW}\\
\bottomrule
\end{tabular}
\end{center}
For all sufficiently large $n$,
\begin{equation}\label{recurrence}
             f_k(n+d_k)=f_k(n)+a_k .
\end{equation}
Equivalently, there are integers $b_{k,0},\dots,b_{k,d_k-1}$ such that
$f_k(n)=(a_kn+b_{k,i})/d_k$ for all sufficiently large $n\equiv i\pmod{d_k}$.
The least eventual period of $f_k(n)-a_kn/d_k$ is $d_k$.
\end{theorem}

A single reduction gives both new recurrences. For $k=6,7$, put
\[
           D_k(G)=d_ke(G)-a_k|V(G)|.
\]
We look for a connected set of $d_k$ vertices incident with exactly
$a_k$ edges and with just one or two neighbours outside the set.
If we find four interchangeable copies, we can delete one while
preserving both saturation and $D_k$. Iterating this operation until
no such four copies remain gives a uniform lower bound on $D_k$ once
we establish a density gap for the remaining graphs. The two directions
of the recurrence come from adding a copy to an extremal graph of
order $n$ and deleting one from an extremal graph of order $n+d_k$.

Section~\ref{upper} gives the construction. Section~\ref{finalperiod}
states the density gap and derives both theorems from it.
In Section~\ref{roots} we adapt the chain decomposition of~\cite{CLW}
and compare path lengths at a common root. If the density gap fails,
then almost every junction in a sequence of counterexamples has a
neighbourhood in which all the local bounds are tight.
Sections~\ref{budget}--\ref{decomp} identify the pieces forced by
equality for the seven-cycle. Section~\ref{sec:hexagon} rules out
equality in such neighbourhoods for the six-cycle.

\section{Interchangeable pieces and the upper bound}\label{upper}

For positive integers $d,a$, a \emph{piece} with parameters $(d,a)$
in $G$ is a connected set $U$ of $d$ vertices such that exactly $a$
edges have at least one end in $U$. We also require that precisely
one or two vertices outside $U$ have a neighbour in $U$. These
vertices are the \emph{terminals} of the piece.
Pieces are \emph{interchangeable} if they are pairwise disjoint,
share the same terminals outside their union and, together with their
incident edges, are isomorphic by maps fixing each terminal. Edges
between terminals are excluded from the count.

\begin{lemma}\label{reduce}
In a $C_k$-saturated graph, two interchangeable pieces allow the
addition of another copy at the same terminals. Four allow the
deletion of one. Both operations preserve $C_k$-saturation.
\end{lemma}
\begin{proof}
Removing the terminals splits a simple path into at most three
parts and a cycle into at most two. Each part meets at most one
piece, since every edge leaving a piece ends at a terminal.

After we add a copy, any $k$-cycle would miss one of the three
pieces. Deleting that piece would leave a graph isomorphic to $G$
and still containing the cycle, a contradiction. Likewise, the ends
of any nonedge lie together in such a copy of $G$, which supplies
a witness.

Now delete one of four pieces. Deletion cannot create a cycle.
For any two nonadjacent surviving vertices, take a witness in the
original graph. If it meets the deleted piece, it misses one of
the other three. Interchanging these two pieces fixes both ends
of the witness and moves it into the remaining graph.
\end{proof}

\tagg{The seven-cycle construction.}

Fix distinct vertices $r,p$. Given a third vertex $m$, a \emph{unit}
at $r,m$ consists of the following $21$ new vertices
\[
 s,z,h,\qquad a_i,d_i\ (1\le i\le3),\qquad
 x_{ij},y_{ij}\ (1\le i,j\le3,\ i\ne j).
\]
Its $28$ edges are
\[
 mz,\ zs,\ zh,\ sr,\qquad sa_i,\ rd_i,\qquad
 a_ix_{ij},\ x_{ij}d_j,\ x_{ij}y_{ij}\quad(i\ne j),
\]
where $sa_i,rd_i$ each occur once for every $i$. Thus $h$ and the
six vertices $y_{ij}$ are leaves. To form a \emph{double unit},
take a new vertex $m$, add $pm$ and place two units at $r,m$.
The ordered terminals are $(r,p)$ and the centre is $m$.
The interior consists of $m$ and the $42$ new vertices of the two
units. In any occurrence of a double unit, the interior vertices
must have exactly the indicated neighbours in the whole graph.
The edge $rp$ may be present or absent. Copies at $(r,p)$ are
always taken to have pairwise disjoint interiors.

For $t\ge2$, start with a triangle $rpqr$ and add $t$ double
units at $(r,p)$ to obtain $G_t$. Thus $G_t$ has $43t+3$ vertices,
$57t+3$ edges and $14t$ leaves. The interior of each double unit
is a piece of parameters $(43,57)$.
Figure~\ref{fig:unit} shows one unit.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 v/.style={circle,draw=ink,fill=white,minimum size=5.7mm,inner sep=.45pt,font=\small},
 b/.style={v,fill=ink,text=white},
 lf/.style={circle,inner sep=1.35pt,fill=wine},
 xt/.style={circle,inner sep=1.75pt,fill=point},
 every path/.style={draw=ink,line width=.57pt}]
\node[b] (p) at (0,0) {$p$};
\node[b] (r) at (0,3.6) {$r$};
\node[v] (q) at (-1,1.8) {$q$};
\node[lf,label=left:{$\ell$}] (ell) at (-1.85,1.8) {};
\draw (p)--(r)--(q)--(p) (q)--(ell);
\node[b] (m) at (1.65,0) {$m$};
\node[v] (z) at (3.45,0) {$z$};
\node[lf,label=right:{$h$}] (h) at (3.45,-.74) {};
\node[b] (s) at (3.45,3.6) {$s$};
\draw (p)--(m)--(z)--(s)--(r) (z)--(h);
\draw[densely dashed] (m)--(1.65,-.94) node[below,font=\footnotesize]{other unit};
\foreach \i/\y in {1/3.6,2/1.8,3/0}{
\node[v] (a\i) at (5.15,\y) {$a_{\i}$};
\node[v] (d\i) at (10.6,\y) {$d_{\i}$};
\draw (s)--(a\i);}
\foreach \i/\j in {1/2,1/3,2/1,2/3,3/1,3/2}{\draw (a\i)--(d\j);}
\foreach \i/\j/\part/\dx/\dy in {1/2/.27/.1/.68,1/3/.27/-.65/.01,
 2/1/.73/-.1/.68,2/3/.73/-.1/-.68,3/1/.27/-.65/-.01,3/2/.27/.1/-.68}{
\coordinate (X) at ($(a\i)!\part!(d\j)$);
\draw[point] (X)--++(\dx,\dy) node[lf]{};
\node[xt] (x\i\j) at (X) {};}
\node[above,font=\footnotesize,inner sep=1pt] at ($(x12)+(-.43,.17)$) {$x_{12}$};
\node[right,font=\footnotesize] at ($(x12)+(.1,.68)$) {$y_{12}$};
\node[b] (rr) at (12,1.8) {$r$};
\foreach \i in {1,2,3}{\draw (rr)--(d\i);}
\end{tikzpicture}
\caption{One unit of $G_t$ and the extra leaf $\ell$ added later at $q$.
Both copies of $r$ represent one vertex. Each $a_i d_j$ with $i\ne j$
is subdivided at $x_{ij}$, with leaf $y_{ij}$. Unmarked crossings are not vertices.}
\label{fig:unit}
\end{figure}

\begin{proposition}\label{construct}
For $t\ge2$, the graph $G_t$ is $C_7$-saturated. In particular
$\sat(n,C_7)\le n+14\lceil(n-4)/43\rceil$ for $n\ge61$.
\end{proposition}
\begin{proof}
Since deleting $r$ leaves a bipartite graph, any seven-cycle
would give a five-edge path in $G_t-r$ between distinct neighbours
of $r$. These neighbours are $p,q$ and the vertices $s,d_i$ of
the units. No leaf can lie on such a path. Once we discard the
leaves, the subgraph of each unit on $s,a_i,d_i,x_{ij}$ meets
the rest of the graph only at $s$. Within this subgraph, paths
between two $d$'s have even length. A path from a $d$ to $s$
has length three or at least seven, since moving
between distinct $a$'s without using $s$ takes at least four steps.
The vertices $p,q$ and all $m,z,s$ induce a tree. Its paths
between distinct $s$'s have length four or six, and those from $p,q$
to an $s$ have lengths three and four, respectively. Hence no
two of the specified neighbours are joined by a five-edge path.

\tagg{Within a unit.}
First consider the subgraph on $r,s,a,d,x$ and the leaves at the
$x$'s. It is invariant under interchanging $r,s$ and $a_i,d_i$
simultaneously and transposing the indices on $x$ and $y$.
For distinct $x_{ij},x_{i'j'}$, a path of length four uses
$a_i s a_{i'}$ or its transpose, and one of length five uses
$a_i s r d_{j'}$. For a path of length six, take
\[
 x_{ij}a_i s a_u x_{uj'}d_{j'} x_{i'j'},\qquad
 u\notin\{i,i',j'\}.
\]
If neither order of the midpoints permits this choice, then $j$
and $j'$ are both the third index outside $\{i,i'\}$. Thus $j=j'$,
and transposing the indices makes the choice possible. Appending
one or two leaf edges to the shorter paths gives the witnesses
involving leaves at distinct midpoints. For $a_i,x_{i'j'}$ use
\[
 a_i x_{ib}d_b r d_{j'} x_{i'j'}\quad (b\ne i,j'),\qquad
 a_i s r d_u x_{i'u}a_{i'} x_{i'j'}\quad (i\ne i',\ u\ne i',j').
\]
The first path has length five and extends to the leaf even when
$i=i'$. Up to symmetry, the following paths cover the remaining
pairs. The last row gives lengths six and five.
\[
\begin{array}{ll}
 a_i s a_u x_{ui} d_i x_{ji} a_j & i\ne j,\ u\ne i,j\\
 a_i s a_u x_{uv} d_v r d_j & u\ne i,\ v\ne u,j\\
 s r d_j x_{uj}a_u x_{ui}d_i & i,j,u\text{ distinct}\\
 s a_i x_{iu}d_u r d_j x_{ij},\quad s r d_u x_{iu}a_i x_{ij}
 & u\ne i,j .
\end{array}
\]

\tagg{Paths to the hub.}
Inside a single unit together with $r$, we use the following path
lengths to $r$.
\[
\begin{array}{c|ccccccc}
 &s&z&h&a_i&d_i&x_{ij}&y_{ij}\\ \hline
 &1,4&2,5&3&2,3,5&1,4,5&2,3,4,5&3,4,5,6
\end{array}
\]
Indeed $s a_i x_{ij}d_j r$ supplies four, and $z,h$ can start towards
$s$. For $a_i$ use $s$, $x_{ij}d_j$, or $s a_j x_{ji}d_i$ before $r$.
For $d_i$ use the edge, $x_{ji}a_j s$, or $x_{ji}a_j x_{ju}d_u$
with $u\ne i,j$. From $x_{ij}$ use $d_j$, $a_i s$,
$a_i x_{iu}d_u$, or $d_j x_{uj}a_u s$. Append a leaf edge for $y$.
By transposition, $s$ reaches each of $a,d,x,y$ in five steps
and each of $a,x,y$ in four. Prepending $zs$ or $hzs$ gives
witnesses from $z$ or $h$, respectively. Let $S,Z$ denote the
corresponding vertices in the other unit at $m$. The remaining
two witnesses are $h z m Z S r d_i$ and $s r S Z m z h$.

\tagg{Across units and at the triangle.}
For vertices in distinct units, join two paths at $r$ whose lengths
sum to six. On one side only, we may extend the list for $z$ by
$3,4$ via $m p r$ or $m p q r$, and the list for $h$ by $4,5$ via $z$.
This leaves only the pair $s,s$. Use $s z m p q r$ on one side
and the edge to $r$ on the other. At most one path uses a centre,
so the paths are disjoint outside $r$ even within a double unit.

Two centres are joined by using $m z s r$ on each side.
A centre reaches $s,d,x,y$ via $m p r$ and four more edges, and
$h,a$ via $m p q r$ and three. It is adjacent to the two $z$'s
of its own double unit. For $z'$ in another double unit use $m z s r p m' z'$.
The paths
\[
 r d_j x_{ij}a_i s z m,\qquad r s' z' m' p m z,\qquad
 r q p m z s a_i,\qquad r p m z s a_i x_{ij}
\]
and the hub lengths cover nonedges from $r$ (primes denote another
double unit). From $p,q$ use one or two steps to $r$ and five or four
more, or go via $r S Z m z h$ to $h$. Finally use $q r s' z' m' p m$.

We may now attach one leaf to $q$. Indeed $q$ reaches every
other old vertex in five steps. For $s,h,a,d,x,y$ use one or
two steps to $r$ and four or three more by the hub lengths.
For $z,m,r,p$, respectively, use
\[
 q r S Z m z,\qquad q p r s z m,\qquad q p m z s r,\qquad q r s z m p .
\]
The new leaf creates no cycle and has a witness to every nonneighbour.
Take $t=\lceil(n-4)/43\rceil$ and delete $43t+4-n$ leaves.
There are $14t+1$ leaves available. We need at most $29$ when $t=2$
and at most $42$ otherwise. Each deletion removes one edge and
preserves every witness between surviving vertices, since a leaf
cannot be an internal vertex of a path.
\end{proof}

\section{Reduction to a density gap}\label{finalperiod}

For $k=6,7$ call a graph \emph{reduced} if it has no four
interchangeable pieces of parameters $(d_k,a_k)$.
\begin{proposition}\label{structural}
For $k\in\{6,7\}$ there exists $\eta_k>0$ such that every sufficiently
large reduced $C_k$-saturated graph $G$ satisfies
\[
           e(G)\ge (a_k/d_k+\eta_k)|V(G)|.
\]
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{main} assuming Proposition~\ref{structural}]
Start with any $C_7$-saturated graph $G$. As long as there are four
interchangeable $(43,57)$ pieces, delete one by Lemma~\ref{reduce}.
Each deletion decreases the order and changes $D_7$ by
$-43\cdot57+57\cdot43=0$. The process ends with a reduced graph.
If its order is sufficiently large, then $D_7\ge0$ by
Proposition~\ref{structural}. For the finitely many smaller orders
we can take a common lower bound. Thus $43e(G)-57|V(G)|$ is bounded
below uniformly in $G$. Proposition~\ref{construct} gives the upper bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{period} assuming Proposition~\ref{structural}]
For $k=6,7$ we have $f_k(n)\le (a_k/d_k)n+O(1)$ by
\cite[Theorem~1.5(a)]{LSWZ} and Proposition~\ref{construct},
respectively. For sufficiently large $n$, the additive constant in
each bound is less than $\eta_k n$. Proposition~\ref{structural}
then guarantees four interchangeable pieces in every extremal graph
of order $n$ or $n+d_k$. We add one copy at order $n$ and delete one
at order $n+d_k$. Lemma~\ref{reduce} gives
\[
 f_k(n+d_k)\le f_k(n)+a_k,\qquad f_k(n)\le f_k(n+d_k)-a_k.
\]
This proves~\eqref{recurrence}.
For $k=3,4,5$ the recurrence follows immediately from the known
formulae for sufficiently large $n$~\cite{EHM,Tuza,Chen},
\[
 f_3(n)=n-1,\qquad
 f_4(n)=\left\lfloor\frac{3n-5}{2}\right\rfloor,\qquad
 f_5(n)=\left\lceil\frac{10(n-1)}7\right\rceil .
\]
For $k\ge8$ the recurrence is part of~\cite[Theorem~2]{CLW}.

By~\eqref{recurrence}, $d_k f_k(n)-a_kn$ is eventually constant on
each residue class modulo $d_k$. These constants are the integers
$b_{k,i}$ in the statement. Conversely, the formula on residue classes
implies~\eqref{recurrence}. Thus $d_k$ is an eventual period of the
error term. To see that it is the least one, let $h$ be any eventual
period. Then $f_k(n+h)-f_k(n)=a_kh/d_k$ is an integer for all
sufficiently large $n$. Since $\gcd(a_k,d_k)=1$ in every row of
the table, $d_k\mid h$.
\end{proof}

\section{Roots, chains and a common identity}\label{roots}

Fix $k\in\{6,7\}$ and suppose that Proposition~\ref{structural}
fails. Then there is a sequence of reduced $C_k$-saturated graphs
of orders $n\to\infty$ for which $e=e(G)$ satisfies
\begin{equation}\label{near}
                  \limsup_{n\to\infty} D_k(G)/n\le0 .
\end{equation}
Indeed, for each $j$ choose a counterexample for $\eta_k=1/j$
of larger order than its predecessor. We work along this sequence
and pass to subsequences as needed. Eventually $e\le2n$.
Throughout the proof, \emph{almost all} means all but $o(n)$,
even when we count junctions or chains. Write $h=k-4$.

\subsection{Removing the roots}

\begin{lemma}\label{threshold}
After passing to a subsequence, there is a set $R$ of $o(n)$
nonleaves covering $G$ within distance $h$ such that in $H=G-R$
every fixed-radius neighbourhood of any $o(n)$ surviving vertices
has degree sum $o(n)$ in $G$. For $k=7$ any two vertices at distance three from $R$
have a common nearest root.
\end{lemma}
\begin{proof}
Let $p_j(n)$ denote the proportion of vertices of degree $j$.
Passing to a diagonal subsequence, we may assume that
$p_j(n)\to p_j$ for every $j$. Taking limits of finite partial sums
gives $\sum_j jp_j\le4$.
Choose an integer $T\to\infty$ so slowly that
\[
          \sum_{j<T}j|p_j(n)-p_j|=o(1),\qquad 4^{T^3}=o(n).
\]
We can meet both requirements at any fixed cutoff before raising it.
Take all vertices of degree at least $T$ as roots. There are at most
$4n/T$ of them. For any set $U$ of $o(n)$ surviving vertices and
any fixed $M$, their degree sum in $G$ is at most
\[
                 M|U|+n\sum_{j>M}jp_j+o(n).
\]
Divide by $n$ and let $n$ and then $M$ tend to infinity.
The degree sum is $o(n)$, so the set together with its neighbours
in $H$ has size $o(n)$. Iteration gives the result for any fixed
radius. Adding roots can only shrink the surviving neighbourhoods.

If a vertex $v$ is farther than $h$ from all roots, add the nonleaves
of its closed three-neighbourhood. This ball has at most $(T+1)^3$
vertices since every vertex at distance at most two has degree below
$T$. Every leaf in the ball has its neighbour there. For a vertex
outside the ball, a shortest path from $v$ has length at most $k-1$
and its third step reaches a nonleaf. This gives the required covering.

For $k=7$, call a pair of vertices at distance three from the
current root set \emph{bad} if their sets of nearest roots are
disjoint. Choose a maximal family of bad pairs such that endpoints
of different pairs are at distance greater than six after removal
of the roots. Any two such endpoints share a nearest root, since
every path of length at most six between them must meet a root.
Orient the chosen pairs and colour the roots independently red or
blue with equal probabilities. For each pair consider the event
that all nearest roots of its first endpoint are red and all those
of its second endpoint blue. These events are disjoint, since the
first endpoint of one pair and the second of another share a nearest root.
Each event has probability at least $4^{-T^3}$,
as each end has at most $T^3$ nearest roots (all three steps of
a shortest path start at nonroots). Thus the chosen pairs have
$o(n)$ endpoints. The endpoints of any bad pair are at distance
at most six in the graph without roots. By maximality, all bad
endpoints lie within distance twelve of the chosen endpoints,
so there are $o(n)$ of them. Add them as roots, replacing each leaf
by its neighbour. Every vertex still at distance three retains
all its former nearest roots.
\end{proof}

The \emph{depth} of $v$ is its distance from $R$ in $G$. We take
$\dist(v,\varnothing)=\infty$. For $k=7$, consider adjacent vertices
of depth three. Shortest paths to a common nearest root must meet
before reaching it, since otherwise they form a seven-cycle with
the edge. From a common vertex of positive depth the paths can
coincide. Both vertices therefore have shortest paths through the
same vertex of depth one. We call this the \emph{common predecessor condition}.
\subsection{Chains}\label{sec:chains}

We first record the common chain properties for $k=6,7$.

Each support has exactly one leaf and degree at least three.
Two leaves at the same support would have no witness, nor would
a leaf and the other neighbour of a support of degree two.
A support $a$ cannot be adjacent to a vertex $v$ of degree two
or to a support $v$ of degree three. In either case let $z$ be
the unique nonleaf neighbour of $v$ other than $a$. A witness
from the leaf at $a$ to $z$ gives an
$a$--$z$ path of length $k-2$. This path cannot use $v$, since it
would then be $avz$. Together with $avz$ it gives a $k$-cycle.

Delete all leaves in one step. The remaining graph is connected
and has minimum degree at least two. Its roots and vertices of
degree at least three are the \emph{junctions}. Denote their set
by $J$. Since there is a root, the edges partition into \emph{chains}
between successive junctions, possibly with coincident ends.
By the support property, a chain with an internal support has length
two and a leaf at its midpoint in the original graph. Give this
\emph{negative chain} the label $-2$. All other chains are \emph{pure}
and are labelled by their length. A junction with a leaf is incident
only with single-edge chains.

On a chain of label $\lambda$, length $t=|\lambda|$ and end depths
$i,j$, the depth at position $a$ is $\min(i+a,j+t-a)$. Its maximum
is $\lfloor(i+j+t)/2\rfloor$. Taking account also of the leaf on
a negative chain gives
\begin{equation}\label{range}
 |i-j|\le t,\qquad i+j+t\le2h+1,\qquad
 \lambda=-2\ \Longrightarrow\ \min(i,j)+2\le h .
\end{equation}
A closed chain is a triangle. Indeed, $t\le2h+1\le k$, and for
$t\ge4$ the vertex two steps along the chain could reach its
junction only in two or $t-2$ steps, too few for a witness.
Every nonroot junction has at least two nonclosed chains.
Connectivity gives one. If it were the only one, the junction would
also lie on a closed triangle. An internal vertex of the triangle
could reach the first neighbour on the sole exit only in two or
three steps. A nonroot junction with exactly two nonclosed chains
has a closed triangle, no leaf and depth at most $h-1$.

\begin{lemma}\label{long}
If two distinct chains of length at least $k-2$ meet, then $k=6$
and both are paths of length four with the same ends.
\end{lemma}
\begin{proof}
Let the chains run from $v$ to $u,w$ with lengths $s,t\ge k-2$.
Take a witness from the first vertex after $v$ on the first chain
to the second vertex after $v$ on the second. Passing directly
through $v$ gives length three. Leaving at $u$ and entering at $v$
takes at least $(s-1)+1+2\ge k$ edges. Leaving at $v$ and entering
at $w$ gives a $v$--$w$ path of length $k-t$ outside the second
chain, forming a $k$-cycle with it. Hence the witness uses $u,w$.
The forced segments have total length $s+t-3\ge2k-7\ge k-1$.
Equality throughout requires $k=6$, $s=t=4$ and $u=w$.
\end{proof}

Call a chain \emph{long} if its length is at least $k-2$ and
\emph{short} otherwise. For $k=6$ every long chain has a root end
by~\eqref{range}. For $k=7$, if $i+j+t=7$, the two consecutive
vertices of depth three have shortest paths directed towards
opposite ends. If one end is a root, its adjacent internal vertex
is the unique first-layer predecessor on that side and is inaccessible
in two steps from the other side. If $i=j=1$ on a nonclosed chain,
the two predecessors are the distinct ends. Both cases violate the
common predecessor condition. Hence $t\le6$, and every long chain
again has a root end. By Lemma~\ref{long}, at most one long chain
meets each root for $k=7$. For $k=6$ at most three meet each root.
Indeed, four would be pure four-edge paths with the same ends,
and their interiors would be four interchangeable $(3,4)$ pieces.
In either case there are only $o(n)$ long chains.

\subsection{The sum of the local surpluses}\label{account}

Set $\beta_v$ equal to $1$ if the junction $v$ has a leaf and to $0$
otherwise. Its demand is $a_k+(a_k-d_k)\beta_v$. We assign to each
chain $Q$ with label $\lambda=\lambda(Q)$ the capacity
\[
 c_\lambda=a_k-(a_k-d_k)\bigl(|\lambda|+\cou_{\lambda<0}\bigr).
\]
Counting the pendant edge of a negative chain, $Q$ accounts for
$|\lambda|+\cou_{\lambda<0}$ edges and $|\lambda|-1+\cou_{\lambda<0}$
vertices outside $J$. Its contribution to $d_ke-a_kn$ is $c_\lambda$.
Each junction together with its possible leaf contributes the negative
of its demand. Summing over all chains, including closed and long
chains, gives
\begin{equation}\label{sum}
 D_k(G)=\sum_Q c_{\lambda(Q)}
         -\sum_{v\in J}\bigl(a_k+(a_k-d_k)\beta_v\bigr).
\end{equation}
The values needed below are
\begin{equation}\label{cost}
 \begin{array}{c|cc|rrrrr}
  &\multicolumn{2}{c|}{\text{Demand}}&\multicolumn{5}{c}{\text{Capacity }c_\lambda}\\
  k&\beta_v=0&\beta_v=1&\lambda=1&2&-2&3&4\\ \hline
  6&4&5&3&2&1&1&0\\
  7&57&71&43&29&15&15&1
 \end{array}
\end{equation}
For $k=6$ a four-edge chain is long. Every short chain has positive
capacity. By~\eqref{range} all capacities are bounded in absolute value.

\begin{lemma}[Equality in neighbourhoods]\label{surplus}
Let each short chain distribute at most its capacity in nonnegative
payments to its nonroot ends.
Allow transfers along edges of $H$ between junctions, with each $v$
sending a total of $O(\deg_G v)$. Partition the nonroot junctions
into singletons and pairs at bounded distance in $H$.
Suppose all amounts have a fixed common denominator and all but
$o(n)$ groups meet their total demand after the transfers.
Then $|J|=\Omega(n)$. For each fixed radius, almost every nonroot
junction has an $H$-neighbourhood of that radius in which every
group met has exact balance and every short chain with a nonroot
end there has used its full capacity.
\end{lemma}
\begin{proof}
If $|J|=o(n)$ along a subsequence, then \eqref{sum} and~\eqref{near}
give a total short-chain capacity of $o(n)$, since the long chains
contribute $o(n)$ in absolute value. Short-chain capacities are bounded
away from zero, so there are $o(n)$ chains. Their lengths are bounded,
contradicting the order of $G$.
Let $S_X$ be the income of group $X$ after transfers minus its demand,
and let $T_Q$ be the unused capacity of a short chain $Q$. Transfers
cancel in the sum. Subtracting the long-chain capacities and adding
back the root demands in~\eqref{sum} gives
\[
 \sum_X S_X+\sum_{Q\ {\rm short}}T_Q
 =D_k(G)-\sum_{Q\ {\rm long}}c_{\lambda(Q)}
    +\sum_{v\in R}\bigl(a_k+(a_k-d_k)\beta_v\bigr)
 =D_k(G)+o(n).
\]
The groups with negative balance contain only $o(n)$ vertices.
Their total deficit is at most the sum of their demands and their
outgoing transfers, which is $o(n)$ by Lemma~\ref{threshold}.
It follows from~\eqref{near} that the nonnegative sum
$\sum_X\max\{S_X,0\}+\sum_Q T_Q$ is $o(n)$.
Since all amounts have a common denominator, only $o(n)$ terms
can be nonzero. Apply Lemma~\ref{threshold} to the vertices of
the unbalanced groups and the nonroot ends of the chains with
unused capacity.
\end{proof}

\subsection{Comparison at a root}
For $r\in R$ and $x\notin R$ put
\[
 a_r(x)=\min\{k,\dist_{G-r}(x,R\setminus\{r\})\},\qquad
 P_r(x)=\{1\le i\le k-2:\text{$x$ reaches $r$ in $i$ steps}\}.
\]
We call the first quantity the \emph{avoiding distance} at the given root.
For each $r$, choose one vertex $x$ for each distinct pair
$(a_r(x),P_r(x))$ attained on $V(G)\setminus R$. Let $Z$ consist of
these representatives and the nonroot ends of long chains.
Then $|Z|=o(n)$ since each root gives only boundedly many pairs.
A nonroot junction is \emph{good} if its distance in $H$ from $Z$
exceeds $300$. By Lemma~\ref{threshold}, almost all junctions are
good, and any fixed-radius neighbourhood of the nonroot exceptions
in $H$ has degree sum $o(n)$.

\begin{lemma}[Comparison at a root]\label{compare}
For $y$ within distance $250$ in $H$ of a good junction, every
$x\notin R$ and every $r\in R$ satisfy
\[
 a_r(x)+a_r(y)\ge k\quad\Longrightarrow\quad k-1\in P_r(x)+P_r(y).
\]
This includes $x=y$.
\end{lemma}
\begin{proof}
Let $x'$ represent $x$ at $r$. Its distance from $y$ in $H$
exceeds $300-250>k-1$, so $x'$ and $y$ are distinct and nonadjacent,
and a witness between them must meet a root. If it avoided $r$,
the segments up to its first root and from its last root would
have total length at least $a_r(x')+a_r(y)=a_r(x)+a_r(y)\ge k$.
Splitting the witness at $r$ and using $P_r(x')=P_r(x)$ gives the
required sum. Only the two lengths are transferred, so the argument
also applies when $x=y$.
\end{proof}

\section{Paths and payments for the seven-cycle}\label{budget}
Throughout Sections~\ref{budget}--\ref{decomp} we take $k=7$.
Every vertex has depth at most three and witnesses have length six.

Let $A,B,C$ denote the nonroot junctions at depths $1,2,3$,
respectively. An \emph{arm} is an incidence with a nonclosed chain.
A \emph{parent} of $a\in B$ is a neighbour $p\in A$. We call $a$
a \emph{child} if it has a parent. A \emph{fork} is a child whose
only arms are one parent edge and two negative chains ending in $A$.
Closed triangles are allowed.

\subsection{Short paths and chain capacities}
Near good junctions, within the range of Lemma~\ref{compare}, all
incident chains are short. Two paths with the same ends whose
lengths sum to seven must meet internally.
In the payment rules, chains within a layer are always nonclosed.
We count closed triangles separately. A simple path with both ends
outside the interior of a closed triangle cannot enter it.
By~\eqref{sum} and~\eqref{cost}, total capacity minus total demand
is $43e-57n$. Negative chains and closed triangles each have capacity
$15$. A triangle pays its full capacity to its junction if the junction
is a nonroot. We omit root demands, which sum to $o(n)$.

Call $p\in A$ \emph{clean} if it has no leaf, a unique root neighbour
$r$, no neighbour in $A$ and no two-edge chain to a root. Under the
first two conditions, the last two say precisely that every neighbour
other than $r$ has depth at least two. Thus $a_r(p)\ge3$ and $p$
has no two-edge path to $r$. We shall use four path restrictions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Distinct negative midpoints are joined by paths of lengths
four, five and six. Take witnesses between their leaves, between
one leaf and the other midpoint, and between the two midpoints,
respectively, and remove the leaf edges.
If $axb$ is negative with $a\in B$ and $b\in A$ clean, then $a$
reaches the root $r$ of $b$ in two steps. Indeed $a_r(x)\ge3$ and
the leaf has avoiding distance at least four. Comparison gives two
$x$--$r$ lengths summing to five, so one is three and starts via $a$.
The same argument excludes a negative chain from a clean end to $C$,
or between clean ends with the same root.
\item A pure three-edge chain cannot share both ends with a two-edge
chain of either sign. A witness from the first internal vertex of
the longer chain to its far end requires a five-edge path between
the ends avoiding its interior. This path avoids the other midpoint
as well, so it forms a seven-cycle with the shorter chain.
\item No pure chain runs from a root $r$ to $C$ in three edges or
from $r$ to $B$ in four. Indeed, on such a chain $rij\cdots v$ we
have $a_r(i)\ge4$ and $a_r(j)\ge3$. From $i$ the only length below
five to $r$ is one, whereas $j$ needs at least two steps. Comparison
forces five steps from $j$ via $v$ to the root, closing a seven-cycle.
\item A pure four-edge chain from $p\in A$ to $a\in B$ forces $pa$
by the common predecessor condition on the two consecutive depth-three
vertices. On a pure three-edge chain from $p\in A$ to $t\in C$
the same condition forces a two-edge path from $t$ to $p$.
Its middle vertex has depth two and is a junction by (b).
\end{enumerate}

\subsection{Prices at the first layer}
Let $h_p$ count negative chains from $B$ to $p\in A$.
A short chain with exactly one root end pays its full capacity to
the other end. Within $A$, split pure two-edge chains equally and
leave four-edge chains unused. Split edges in this layer equally with one exception.
A support with exactly one root neighbour and one neighbour in $A$
is \emph{thin}. It receives $28\frac12$ on the edge to that neighbour
if the latter is not thin. A \emph{link} within $A$ is a negative
chain or a pure three-edge chain. A negative link with exactly one
clean end pays it $15$. Every other link pays seven to each end and
keeps one in reserve.

To price negative chains from $B$ to $A$, let $U$ consist of the
clean vertices $p$ that lie on no closed triangle and whose arms,
apart from the root edge, all belong to the following list.
\begin{itemize}
\item An edge to a child whose sole parent is $p$ and whose other
arms are two-edge chains of either sign to $A$ or three-edge chains
to roots. The child may lie on closed triangles.
\item A negative chain from $B$ (counted by $h_p$).
\item A link giving seven or a pure two-edge chain to $C$ (counted by $m_p$).
\end{itemize}
In particular, a child of $p\in U$ reaches the roots in two steps only
through $p$. The vertex $p$ reaches its root $r$ in neither two nor
three steps, since a negative link at $p$ goes to a clean end with a
different root by (a).

On each negative chain from $B$ to $p\in A$, the target $p$ receives
$\theta_p$ and the source keeps $15-\theta_p$.
Call $p$ a \emph{paying target} if $p\in U$, $h_p>0$ and $m_p\le1$.
For a paying target, set
\[
 \theta_p=\begin{cases}
  8 & h_p+m_p=1,\\
  7 & h_p+m_p=2,\\
  14/3 & h_p+m_p\ge3 .
 \end{cases}
\]
Set $\theta_p=1/2$ at every other clean target and $\theta_p=0$
at unclean targets. The price depends only on the target.
\subsection{One payment rule for the third layer}

For $t\in C$, the \emph{principal arms} are the edges from $t$ to
$B\cup C$ and the pure two-edge chains from $t$ to $A$.
We call an edge $tb$ to $B$ \emph{protected} if $b$ is a support
with sole parent $p$ and either $p$ has a leaf or $p$ is clean
and $b$ has no edge to another child of $p$.

\begin{lemma}\label{outer}
The following rule gives $t$ strictly more than $57$.
Assign $t$ a payment of $15-1/16$ on three-edge arms, $15$ on
negatives, $21\frac12$ on principal arms and $15$ on two-edge
chains to $B$. If there are fewer than two principal arms,
make one adjustment.
\begin{itemize}
\item If the only principal arm is an unprotected edge to $B$
or a pure two-edge chain to $A\setminus U$, raise its payment to $27\frac14$.
\item In every other case, including that of no principal arms,
raise the payments on two-edge chains to $B$ to $21\frac12$.
\end{itemize}
Give the balance of each chain between layers to its other end.
\end{lemma}
\begin{proof}
The possible arms follow from~\eqref{range}, the common predecessor
condition and (a)--(d). There are at least three arms. Four payments
suffice. With three arms, two payments of $21\frac12$ or one of
$27\frac14$ suffice, since $27\frac14+2(15-1/16)=57+\frac18$.
In every remaining case each arm of label $1$ or $2$ pays
$21\frac12$. We need only consider triples with at least two arms
of label $-2$ or $3$.

First consider two negatives $txp,tyq$. If $p=q$, paths of
lengths four and five between $x,y$ require paths of lengths two
and three from $t$ to $p$ avoiding $x,y$. Both must start along
the third arm, so it cannot be a two-edge chain.
If $p\ne q$, the leaves at the midpoints give a common root $r$
of $p,q$. A five-edge path between $x,y$ cannot run through $p,q$
at its two ends. By depth, the middle three edges would avoid $t$
and form a seven-cycle with $pxtyq$. Hence, up to symmetry, there
is a three-edge path from $t$ to $p$ avoiding $x,y$. This path must
meet $tyqrp$ internally. By depth, the meeting point can only be
$q$, so we obtain a two-step route from $t$ to $q$. The case of
equal targets rules out a negative chain for this route.

In either case the third arm begins a two-step route to the target
of a negative chain. The target is unclean by (a) and has no leaf
by the support property. If the intermediate vertex is a junction,
it lies in $B$ and has the target as a parent. The third arm is
therefore an unprotected edge to $B$ or a pure two-edge chain to
$A\setminus U$, so it qualifies for the higher payment.

Now suppose one of the two arms has length three. By (d)
the remaining arm is an edge $tb$ to $B$. Suppose it is protected.
Every three-edge arm must end at the sole parent $p$ of $b$.
Thus $p$ has no leaf and is clean by protection.
The leaf at $b$ has unique nearest root $r$, the root of $p$.
If the other arm is negative, its target is distinct from $p$
by (a) and adjacent to $r$ by Lemma~\ref{threshold} applied to
the two leaves. This gives a seven-cycle with $pr$ and the
three-edge arm. For two three-edge arms $pijt,pi'j't$, a witness
between $i,i'$ requires a further three-edge path $tbcp$.
Since $b$ is a support, $c$ is a junction. It cannot be a second
parent of $b$, so it is another child of $p$, contrary to protection.
\end{proof}

Split chains within $B$ equally. On a pure chain from $B$ to $A$
of length two, three or four, give the $B$ end $14\frac34$, $15$
or $1/2$, respectively, and the balance to $A$. Credit each child
with $43$ per parent edge.

\tagg{A four-step path.}
Suppose all shortest paths from $b\in B$ to the root set end at $r$
and $bxq$ is a negative chain with paying target $q$. If $b$ reaches
$r$ in four steps, it has an edge to $B$ or $C$ paying $21\frac12$.
Indeed, by (a) the root of $q$ is $r$. The four-edge path meets
$bxqr$ internally, and using $x$ would also require $q$. Since $q$
reaches $r$ in neither two nor three steps, it must be the penultimate
vertex. Trace the first three edges backwards from $q$. No child of
$q$ reaches another vertex of $B$ in two steps avoiding $q$. A negative
link would give $b$ a parent with a different root, and a pure link
ends in $A$. Thus we traverse an incoming negative chain
at $q$ or a pure two-edge arm to $C$, followed by an edge to $b$.
This edge pays $21\frac12$ at $b$ in either case, since in the
second case there are two principal arms at the third-layer end.

\begin{lemma}[Two steps to a root]\label{rootstep}
Every parentless $b\in B$ receives more than $57$.
If $b$ has a sole parent with one root neighbour and $b$ also has
a two-edge chain to a root, then $b$ receives more than $71$.
\end{lemma}
\begin{proof}
A parentless $b$ has a two-edge root chain since it has depth two.
In both cases the midpoint of such a chain prevents $b$ from having
a leaf. For a negative chain $bzr$, the leaf at $z$ has avoiding
distance at least four and reaches $r$ in two steps but not in three.
Self-comparison forces four steps, giving a second two-step route
from $b$ to $r$. Two negative chains with the same ends require a
third such route by the four-step condition on their midpoints.

Two pure root chains give $58$. With a parent, one pure root chain
or two negative ones suffice. If these payments and the possible
parent edge do not suffice, all shortest paths to the root set end
at the same root $r$. Indeed, with a parent only a single negative
chain remains, and the second route goes through the parent. Without
a parent we have one pure chain, one of each sign or three negative
chains, since $29+2\cdot15>57$ and $4\cdot15>57$.

In each remaining case $b$ reaches $r$ in four steps. For a
negative midpoint $z$, the witness from its leaf to $b$ leaves
five steps from $z$ to $b$, necessarily starting via $r$.
For a unique pure chain $bzr$ without a parent, $a_r(z)\ge4$
and the only length below four from $z$ to $r$ is one.
Self-comparison gives five, starting via $b$.

If $b$ sends a negative chain to a paying target, the four-step
observation gives an extra edge. The source keeps at least seven
on the chain, so the two payments total at least $28\frac12$,
enough even if the root contributes only $29$.

Suppose there is no such target. Without a parent, a three-edge
chain to $B$ is impossible and a two-edge chain $bit$ to $C$ forces
$bt$. In either case the common predecessor of the consecutive depth-three
vertices is a root-chain midpoint with $b$ its only nonleaf neighbour
at depth two. Thus $bit$ and the unprotected $bt$ give at least
$14+15\frac34>28$. In the absence of $bit$ every
extra payment is at least $14\frac12$, since (c),(d) exclude
four-edge arms. One pure root chain needs two such payments,
available by the degree condition including any triangle.
With root receipts at least $44$ one suffices, and the four-step
route needs an extra arm.

With a parent $p$ and a negative $bzr$ we have $43+15=58$.
The leaf at $z$ forces a five-edge path from $z$ to $p$ meeting
$zbp$ internally. If it starts via $r$, it reaches $b$ just before
$p$, since $br$ is absent and there is no two-step route from
$r$ to $b$ off $z,p$. If it starts via $b$, the remaining four
steps meet $bzrp$ internally, hence at $r$. For the same reasons,
$r$ is then the penultimate vertex. Either way $b$ reaches $r$
in three steps off $z,p$. By (b) this route is not a three-edge
chain. It uses an edge to $B$ or a two-edge arm to $A$, paying
at least $14\frac12$.
\end{proof}

\subsection{Returns from children}
After meeting its demand, a child with one parent returns its full
surplus to that parent. A child with several parents returns
$14\frac14$ to each. For a fork with targets $b,d$ the surplus is
$16-\theta_b-\theta_d\ge0$, plus $15$ for each closed triangle.

\begin{lemma}\label{arbitrary}
Each nonfork child meets its demand and returns at least $1/2$
per parent. It returns more than $14$ per parent if it has several
parents, or if it has a direct neighbour in $B$, no leaf and no
four-edge arm.
\end{lemma}
\begin{proof}
With at least two parents, keeping $43-14\frac14$ per parent edge
covers $57$, and with at least three it covers $71$.
A support with exactly two parents has another edge paying
at least $15\frac34$. A support with one parent has
two such edges, giving at least $3\frac12$ in excess.

Let $a$ be a nonsupport with sole parent $p$. Its $w$ four-edge
arms all end at $p$ by (d). Set these aside. Beyond the parent edge
each payment is at least $7$, and only negatives to $A$ can pay less
than $7\frac12$. Thus two payments cover $14\frac12$ unless both
come from negatives. Two negatives still cover $14$. Unless $a$ is
a fork, it has another arm, and even a four-edge arm pays $1/2$.
An edge to $B$ pays $21\frac12$, so with any further payment of
at least $7$ the return exceeds $14$.

It remains to check the number of payments when $w>0$.
On a chain $p x_1 x_2 x_3 a$, a witness from $x_1$ to $a$ needs
a five-edge $p$--$a$ path. Hence $a$ must have a neighbour $z$ outside the
parent edge and the four-edge chains, ignoring triangles.
Suppose $z$ is the only one. If $w=1$, a witness from $x_1$ to $z$
cannot begin $x_1 x_2 x_3 a$. The last three steps would then start with
$ap$ and give a two-edge path from $p$ to $z$ closing a seven-cycle
with $p x_1 x_2 x_3 a z$. Starting $x_1 p$ requires five edges from $p$ to $z$
meeting $paz$ internally. This forces the last edge $az$ and a four-edge path from $p$ to
$a$ avoiding $x_1,z$, impossible. If $w\ge2$, a witness between
the middle vertices of two four-edge chains requires a two-edge
path between $p$ and $a$, hence $pz$. The five-edge path already
required must end via $z$, so $z$ is not internal to a chain.
It is in $B$ since $p$ is the sole parent. This gives at least
$21\frac12+1-14>1/2$ in excess. When $w=0$, the degree
condition or an extra closed triangle supplies the required number
of payments.
\end{proof}

In particular, suppose a parent has just one root neighbour.
Any child that reaches a root in two steps avoiding this parent
returns more than $14$ to it. Indeed, the route uses a second
parent or a two-edge root chain. Apply Lemma~\ref{arbitrary}
in the first case. In the second, a sole-parent child has no
leaf and returns more than $71-57=14$ by Lemma~\ref{rootstep}.
\section{A common bound for the first layer}\label{stars}
We now add up the returns from the children of each parent.
In a few cases we pair two first-layer vertices and check their
combined balance. Each vertex in $A$ receives $43$ from a root edge
and still needs $14$ if it has no leaf or $28$ if it has one.

\begin{lemma}\label{stars-core}
Where the local rules apply, the first-layer vertices can be
partitioned locally into singletons and pairs at distance at most
three in $H$ so that each group meets its demand. Every group
meeting $A\setminus U$ has strict surplus. If the radius-$64$
neighbourhood of a parent in $H$ lies in this region and has
neither strict surplus nor unused reserves, the parent has three
forks, one link and no incoming negative. The six negative arms
of the forks go to three targets, twice to each.
\end{lemma}

We first show how a restriction on the targets of a fork forces
negative chains in the reverse direction. We then treat $U$ and its
complement separately, using Lemma~\ref{compare} throughout.

\subsection{A target with one incoming chain}

Consider a fork $a$ of a clean $p$ with two paying targets $b,d$,
on chains $axb,ayd$. They have the same root $r$ as $p$ by (a).
The three vertices $p,b,d$ are distinct. Repeated targets would
require a third two-edge path from $a$ to that target by the four-step
condition on $x,y$, impossible at the fork. If $b=p$, five steps
from $y$ to $p$ must meet $yap$ internally. They can enter $a$
only from $y$, since entering from $x$ would already use $p$.
Both exits then finish too soon.

Every two-edge path from $B$ to $b$ is a negative chain. Neither
the root nor a child of $b$ has a neighbour in $B$ that could
complete such a path to $b$. The other arms follow the list for $U$.
If $h_b=2$, the other source is another child of $p$. It cannot be
$a$. A four-edge path between the midpoints requires a common
neighbour of the sources, since neither has a second two-edge path
to $b$. Among the neighbours of $a$ only $p$ can serve.

\begin{lemma}\label{two-returns}
Let $a$ be a fork of a clean $p$ with paying targets $b,d$.
Suppose that $h_b=1$, that no pure three-edge chain joins $p$ to
$b$, and that $p$ has no pure two-edge chain to $B$.
Then at least two distinct negative chains go from children of
$b$ to $p$. We do not require their sources to be distinct.
\end{lemma}
\begin{proof}
Besides $br,bxa$ and the edges to its children, $b$ has at most
one arm. Suppose this arm is a negative link $bzw$. Then $w$ is
clean and has a different root. A four-edge path between $x,z$
requires a second two-edge path between $a,b$ or between $b,w$,
or a two-edge path between $a,w$. The first is impossible at $a$.
For the second, the root of $b$ is not adjacent to $w$ and no
child of $b$ can also be a child of $w$. The third would require
$pw$ or $d=w$.

A pure two-edge chain $bit$ to $C$ would give $a_r(i)\ge4$ and
$a_r(t)\ge3$. Comparison at $r$ forces four steps from $t$ to $r$,
since $i$ needs at least two and cannot use three. These steps must
meet $tibr$ internally and hence end via $b$. A three-edge path
from $b$ to $t$ avoiding $i,r$ cannot start through a child,
by the arm list for $U$. Starting with $bxa$ would require the
edge $at$, impossible at the fork. Thus the optional arm can
only be a pure three-edge link.

There is no four-edge path from $b$ to $d$ avoiding $x,y$.
Starting via $r$ would require a three-edge path from $d$ to $r$.
Starting through a child or along a link would either require an
edge within $A$ at $d$ or end at a root. Hence the five-edge path
from $y$ to $b$ must begin with $yap$. Traced backwards, the last
three edges cannot leave $b$ via $r,x$ or a link. They therefore
form a path $bvwp$ with $v$ a child. Since $p$ has no pure two-edge
chain to $B$, the chain $vwp$ is negative.

Suppose this is the only return. Five steps between $x,w$ require
three steps from $\{a,b\}$ to $\{v,p\}$ avoiding $x,w$. From $a$
to $p$ we would need $dp$, and from $b$ to $v$ an edge within $A$
at $b$, by the arm list at $v$. From $a$ to $v$ we would need $dv$
or a second two-edge path from $p$ to $v$. The former gives $v$
another parent, and the latter is itself another negative return.
Thus we have three steps from $b$ to $p$ avoiding $x,w$, giving
a second return as above.
\end{proof}

\subsection{A single inequality on \texorpdfstring{$U$}{U}}

Fix $p\in U$ with root neighbour $r$. In this subsection write
$j=h_p+m_p$. A nonfork child returns at least seven. Indeed, each
payment apart from the parent edge is at least seven, and only
negative chains can pay less than $14\frac34$. Two payments suffice
unless both come from negative chains. In that case there is a third
payment unless the child is a fork. A child with no paying target
returns at least $2\cdot14\frac12-14=15$.

Each arm counted by $m_p$ pays at least seven. Suppose first that
$j\ge2$. The sum of the incoming prices and $7m_p$ is at least $14$.
This is immediate for $m_p\ge2$. For $m_p\le1$ the sum is $14$
if $j=2$ and at least $14j/3$ if $j\ge3$. Any child yields a strict
surplus unless it is a fork whose two targets each charge eight.
Each such target has a single incoming chain and no link.
Applying Lemma~\ref{two-returns} at both targets gives $h_p\ge4$,
so the incoming prices and $7m_p$ alone exceed $14$.

We may therefore assume that $j\le1$. The degree condition now
guarantees a child. We may also assume that every child has a
paying target, since otherwise its return alone suffices.

If $h_p=0$, a sole two-edge arm to $C$ is impossible by the
comparison for $bit$ in the preceding proof, now without the
incoming chain $bxa$. A negative link goes to a clean end with
a different root. In the absence of a negative link, every route
to another root avoiding $r$ needs at least four steps. Thus
$a_r(p)\ge4$ and self-comparison forces five steps to $r$.
They cannot start via
a child $a$. A paying target on $axb$ would, by the four-step
observation in Section~\ref{budget}, force an edge from $a$ to
$B$ or $C$, impossible at a child of $p\in U$. Thus $m_p=1$
and the arm is a link. For a pure link its other end must reach
$r$ in two steps.

Give this parent the link reserve. No link has two such claimants.
For each claimant, the leaf on a negative chain from one of its
children to a paying target has depth three and unique nearest
root $r$. By Lemma~\ref{threshold} two claimants would have the
same root. This is impossible for a negative link by (a), and
for a pure link because neither clean end reaches that root in
two steps. The latter argument also excludes a pure link from
this parent to a paying target of one of its children.

In every remaining case $j=1$, and the parent receives eight
from either the incoming chain or the link. A nonfork or a fork
with a nonpaying target returns more than the remaining six.
We are left with $c$ forks, all of whose targets are paying.
Each target $b$ satisfies $h_b\ge2$ by Lemma~\ref{two-returns},
since $h_p\le1$ and we have just excluded the obstructing pure
link. Let $u$ count those of the $2c$ incidences for which
$h_b+m_b\ge3$. Ignoring closed triangles, a fork returns two when
both targets charge seven. Each incidence counted above increases
the return by seven thirds. Thus the surplus is exactly
\begin{equation}\label{star-cost}
                 2c+\frac73 u-6.
\end{equation}
For $c=1$ we have $u=2$, since a target with $h_b=2$ needs a second
child of $p$. For $c=2$, even one incidence counted by $u$ gives
a strict surplus. Thus equality holds only for $(c,u)=(3,0)$, and
the only negative case is $(2,0)$, with a deficit of two.
Each closed triangle at a child adds $15$ to the balance.
\tagg{Pairing the deficit.}
Suppose a deficit remains. For $(c,u)=(2,0)$ both forks $a,f$ have
the same two targets $b,d$, with $h_b=h_d=2$ and $m_b=m_d=0$.
Write their chains as
$axb,azd,fwb,fyd$. A witness between $x,y$ needs four steps
from $\{a,b\}$ to $\{f,d\}$ avoiding $x,y$. Between $a,f$ the
first and last internal vertices lie in $\{p,z\},\{p,w\}$,
forcing a repetition, $pb,pd$ or $b=d$. Between $b,d$ a start via
$r$ or a child fails as in Lemma~\ref{two-returns}, and $bwf$ leaves
no two-edge route to $d$ avoiding $y$. A mixed choice, say $a,d$,
must start via $p$, since $azd$ would finish too soon.
Reading the remaining three steps backwards from $d$, we cannot
use $r$ since $p$ has no two-step path to $r$. The incoming chains
would use $y$ or repeat $a$, and $d$ has no link.
We obtain a negative chain from a child of $d$ to $p$.
The other mixed choice is symmetric.

Consequently $h_p=1$. Pair $p$ with the parent $s\in\{b,d\}$ of
the unique source. Both incoming chains at $s$ come from children
whose sole parent is $p$, so $s$ cannot be paired with anyone else.
Since $h_s=2,m_s=0$, the incoming chains meet the remaining demand
at $s$. All returns from the children of $s$ are therefore surplus.
A nonfork or a fork with a nonpaying target suffices. Otherwise,
the only possible target with one incoming chain is $p$, by
Lemma~\ref{two-returns} at $s$. Thus at most one incidence costs
eight. With at least two forks the surplus is at least $1+2=3$.
With just one, its other target cannot have two incoming chains,
as this would require a second child. The surplus is then at least
$16-8-14/3>2$. In either case the pair has a strict surplus.

\subsection{A component bound for the remaining children}

\tagg{Two cases with small returns.}
First consider a clean vertex $p\notin U$ whose receipts apart from
$pr$ total at most $14$. It has no closed triangle,
no additional root chain of length at most three, no pure two-edge
chain to $A$ or $B$ and no negative link to an unclean end.
Each would pay more than $14$.

We need two path restrictions at clean vertices. There is no
four-edge chain $p x_1 x_2 x_3 b$ to a root or to $A$. For $b=r$,
self-comparison at $x_3$ forces five steps to $r$ and hence two
from $p$. For another root compare $x_3,x_2$ there as in (c).
For $b\in A$ compare $x_1,x_2$ at $r$. Their avoiding distances
are at least four and three. Since $x_1$ cannot use three steps,
$x_2$ must use four via $x_3,b$, closing a seven-cycle with $r p x_1 x_2$.
For a three-edge chain $p x_1 x_2 a$ to $B$ the same comparison forces
three steps from $a$ to $r$ meeting $a x_2 x_1 p r$ internally.
The meeting must be at $p$, so there is a two-edge path from
$a$ to $p$. Its midpoint is a child of $p$ by (b) and cleanness.

By the return bound at the end of Section~\ref{budget},
all children reach the roots in two steps only via $p$. Thus
$p$ has no three-edge path to $r$, using also (a) on negative links.
A four-edge chain $p x_1 x_2 x_3 a$ to $B$ forces $pa$ by (d).
Self-comparison at $x_1$ then forces four steps to $r$, since
$a_r(x_1)\ge4$ and $x_1$ has two but not three steps to $r$.
This is impossible through either end. All four-edge arms at
the children are excluded as well by (d).

We now obtain a similar bound for a second class of vertices.
Let $p$ be a support with one root neighbour $r$, no neighbour in
$A$ and total returns from its children of at most $28$. Its leaf
reaches $r$ in two steps but not in three and has avoiding distance
at least four. Self-comparison gives a path $pvur$ through a child
$v$. Set $v$ aside. Its return exceeds $14$, so the remaining
children together return less than $14$.
There is at least one, and none has a two-edge route to a root off
$p$ or a four-edge arm. No three-edge chain joins one of them to
$v$, since the path via $p,r,u$ has length four.

In either case let $X$ consist of the children still under
consideration. We claim that no member has a neighbour in $B$ or
a leaf. At a nonsupport, such an edge would give a return greater
than $14$ by Lemma~\ref{arbitrary}. Two adjacent children in $X$
would therefore both be supports, each returning at least
$21\frac12+15\frac34-28=9\frac14$. Their combined return is too large.

A support child with no neighbour in $B$ must reach $r$ in three
steps by comparison with its leaf, since its avoiding distance is
at least four. Neither $p$ nor a neighbour in $C$ can supply this
path. If the support child has a neighbour in $B$, the protection
rule gives it at least $21\frac12$ on each edge other than the
parent and leaf edges by Lemma~\ref{outer}. It therefore returns
at least $15$, proving the claim.

A negative $axb$ from $a\in X$ to a paying target forces $br$ by (a).
In the support case $paxbr$ must meet $pvur$ internally, forcing
$b=u$, impossible since a child of $b\in U$ would have two parents.
In the clean case compare $p$ with the leaf at $x$. That leaf
has avoiding distance at least four, hence needs five steps to $r$.
Since $b$ has no three-edge path to $r$, we obtain
\[
      a\text{ reaches }r\text{ in three steps avoiding }x .
\]
Such a route cannot start through $p$. It needs another two-edge
arm to $A$ or a three-edge root chain.

Every two-edge chain $ait$ from $X$ to $C$ gives $14$ at $a$.
Indeed $i,t$ have common predecessor $p$, so $t$ reaches $p$ in
two steps. If these form a chain, $p$ cannot be a support, and
the chain is pure by (a), with $p\notin U$. Otherwise $t$ has
a direct neighbour among the children. That edge is unprotected.
No member of $X$ is a support, and the child set aside has a
second parent or a two-edge root chain. In the latter case it
cannot be a support either. Thus $t$ has a principal arm eligible
for the higher payment when it is the only one. In all cases
Lemma~\ref{outer} takes just $15$ at $t$ on $ait$.

\tagg{Sum over connected components.}
Every three-edge chain to $B$ with one end in $X$ has both ends
in $X$, by the common predecessor condition and the exclusion of
$v$ above. Regard these chains as the edges of a loopless
multigraph on $X$. For each vertex $a$, let $W_a$ be the sum of the
remaining payments, including those from closed triangles but
excluding the parent edge. Then $W_a=0$ or $W_a\ge14$. Indeed,
every remaining payment is at least $14$ except those on negative
chains to paying targets. Each of these pays at least seven and,
by the three-step requirement, cannot occur alone.

Consider a component with $N$ vertices, $M\ge1$ edges and $z$
vertices with $W_a>0$. Each edge contributes fifteen in total and
each vertex needs fourteen beyond the parent edge. Thus the
component returns at least
\[
                        15M-14(N-z).
\]
In a tree $z\ge2$ by the degree condition, giving at least $N+13$.
If $M>N$ or if $M=N$ and $z>0$, the bound again exceeds $14$.
Thus only $M=N$ and $z=0$ remain. Each vertex then has degree at
least two in the component, which is therefore a cycle, possibly
two parallel edges. Take two chains $aixb,ajyc$ of this cycle.
A witness between $x,y$ cannot use $a$ twice. Using it once
requires three steps from $a$ to a far end avoiding both chains,
impossible since the only exit is to $p$ and the far end has no
two-edge path to $p$. Using both far ends requires four steps
between them. They cannot coincide. Using both parent edges
would repeat $p$, while using a three-edge chain would require
an edge within $B$. This excludes every nontrivial component.

Each remaining child has at least two payments besides the parent
edge. Without a negative to a paying target it returns at least $14$,
settling the support case. In the clean case equality leaves no other
positive receipt. Thus $h_p=0$ since each incoming negative pays $1/2$.
A fork returning zero has two targets charging eight. Each such $b$
has $h_b=1$ and $m_b=0$, so no pure three-edge chain joins $p$ to $b$.
We excluded pure two-edge chains from $p$ to $B$, so
Lemma~\ref{two-returns} gives $h_p\ge2$, a contradiction.
No child has a neighbour in $B$, so $p$ has no three-edge chain to $B$.
Every other extra arm pays positively, leaving only the root and
one child, impossible.

Every child therefore has a negative to a paying target. With three
or more payments one of at least $14$ would give a return of at least
$14$. With two, the other must supply the three-step route above.
Thus all children have the arm lists required for $U$. In particular
none meets $C$ directly, ruling out a three-edge chain from $p$ to
$C$ by (d). We have $p\in U$, a contradiction.

\subsection{Completion and equality}

\begin{proof}[Conclusion of the proof of Lemma~\ref{stars-core}]
Each remaining nonsupport has a strict surplus from an extra root
neighbour, an edge within $A$ or a two-edge root chain. The same
holds for a support with two root neighbours or two neighbours in
$A$, and for a thin support whose neighbour in $A$ is not thin.

Pair adjacent thin supports $p,q$. If their children together give
at most $13$, each side has a child and all two-step routes from
these children to roots go via their own parent. On each side there
is a depth-three vertex with that side's unique nearest root. A
child's leaf, the leaf of a negative to a paying target, or the
first internal vertex on a three-edge chain to $B$ or two-edge
chain to $C$ suffices. Otherwise all payments besides a parent
edge are at least $14\frac12$, giving at least $15$ back.
Thus the two roots coincide by Lemma~\ref{threshold}.
The leaves at $p,q$ require four steps between their supports.
Starting or finishing via the common root would give a forbidden
alternative two-step route. Hence two children from opposite sides
share a neighbour. It cannot be in $A$ or be a root.
An internal midpoint gives at least $14\frac12+7-14=7\frac12$
back on each side. A junction in $B$ or $C$ gives a payment
of at least $21\frac12$ on each side, since in $C$ it has two
principal arms. Even a support child then returns at least
$9\frac14$. Both bounds contradict the total of $13$.

Finally, consider a neighbourhood with no strict surplus and no
unused reserves. Only vertices of $U$ remain in the first layer.
Every parent $p$ must attain equality in~\eqref{star-cost}. Thus
$h_p+m_p=1$, and $p$ has three forks and no triangles. All six
target incidences have price seven and target multiplicity two.

A parentless source has strict surplus by Lemma~\ref{rootstep}.
Every other source is a child of a parent satisfying the same
equality. Hence every nearby target $b$ satisfies $h_b=2$.
This rules out $h_b=3$ and $m_b=0$ even though the three incoming
chains alone would pay exactly $14$. It follows that $h_p=0$ and
$m_p=1$. Lemma~\ref{outer} excludes $C$, so $p$ has one link
and takes its reserve. Each target receives two chains from
distinct children of $p$. There are therefore three targets,
none of which has children or links.
\end{proof}

\section{Counting the pieces for the seven-cycle}\label{decomp}
\begin{proof}[Proof of Proposition~\ref{structural} for $k=7$]
Apply Lemma~\ref{surplus} to the first-layer groups of
Lemma~\ref{stars-core} and the singletons in $B,C$. All amounts
are multiples of $1/48$, and each child returns at most a constant
times its degree. The rules inspect only incident chains, children
at their ends and the targets of those children with their arms
and children. These chains have length at most four, and paired
vertices are at distance at most three. The component estimate in
Section~\ref{stars} only justifies the bound. Thus a ball of radius
$64$ in $H$ with incident root ends recorded suffices to determine
all payments and pairs. Where the rules are unavailable, omit the
corresponding payments, transfers and pairings, leaving unmatched
vertices as singletons. Only a fixed-radius neighbourhood of the
nonroot exceptions in $H$ is affected, so only $o(n)$ junctions
can lose income by Lemma~\ref{threshold}.

Take a ball of radius $128$ about a typical nonroot junction.
By Lemmas~\ref{surplus} and~\ref{threshold}, we may assume that
all junctions in the ball are good, every group meeting it is
balanced and every short chain with a nonroot end there uses its
full capacity. Lemma~\ref{stars-core} applies throughout the concentric
ball of radius $64$. It contains no vertex of $C$ or parentless
vertex of $B$. A first-layer vertex that is neither a parent nor a
target has exactly two links. Both lead to parents, since each
reserve has been used.

The three children of each parent send six negative chains to
three targets, two to each. The parent, its children, the targets
and the six midpoints with their leaves form a set of $19$ vertices.
The parent and its targets share a root $r$. Every midpoint leaf has
$r$ as its unique nearest root. By Lemma~\ref{threshold},
the same $r$ serves all these sets, even in different components.

Each parent uses the reserve of its unique link, so the other end
cannot be a parent. Nor can it be a target, since a target has no
nonroot arms besides its two incoming negative chains. The link
therefore leads to a vertex with two links, the second of which leads
to a different parent. The two sets of $19$ vertices are disjoint,
since both chains entering any one target come from children of a
single parent. Each link adds two vertices, counting its leaf if
present. This accounts for every arm, so the entire component
of $H$ has $2\cdot19+1+4=43$ vertices.
Each set contributes four root edges, three child edges and
$6\cdot3$ edges from its negative chains and leaves. The joining
vertex contributes a root edge and its two links contribute three
edges each. Thus $2(4+3+18)+1+6=57$ edges meet the component.
We can trace all these arms within the chosen ball from any junction
of the component. There are $\Omega(n)$ such junctions and at most
$43$ per component, giving $\Omega(n)$ components. Their only
possible terminals are $r$ and the unique root neighbour of the
vertex joining the two sets. Thus there are at most $1+|R|=o(n)$
terminal sets, each with boundedly many isomorphism types fixing
the terminals. Four pieces must be interchangeable, a contradiction.
\end{proof}

\section{Excluding equality for the six-cycle}\label{sec:hexagon}
\begin{proof}[Proof of Proposition~\ref{structural} for $k=6$]
Let $A,B$ denote the nonroot junctions at depths one and two.
Work near good junctions, where all incident chains are short.
The following consequence of Lemma~\ref{compare} applies even to
leaves and internal vertices of chains. If $v$ has depth two and
a unique nearest root $r$, then $a_r(v)\ge3$. In a self-comparison
the only sum up to order is $5=2+3$, so $v$ also reaches $r$ in
three steps.

In particular, no negative chain joins $B$ to a root, since its
midpoint leaf reaches that root in two but not three steps.
On a three-edge chain $buvr$ from $B$ to a root, $u$ has unique
nearest root $r$. Its three-step path must start via $b$, giving
a two-step route from $b$ to $r$ off the chain.

By~\eqref{cost}, demands are $4$ or $5$ and the short chains
of labels $1,2,-2,3$ have capacities $3,2,1,1$, respectively.
A short chain with exactly one root end pays its full capacity to the
nonroot end. Leave chains with two root ends unused, even when the
ends coincide. Split all other short chains equally between their
incidences except that an $A$--$B$ edge pays one to $A$ and two to
$B$. Thus a closed triangle pays one at a nonroot junction.

Each $x\in A$ receives three from a root edge. A support needs
five and has at least two further edges, each paying at least one.
Equality requires exactly two, both leading to $B$. A nonsupport
needs four. A closed triangle and a second exit give a strict surplus.
Otherwise at least two further arms each pay at least $1/2$.
Equality requires exactly two three-edge chains to $A$ by~\eqref{range}.

A vertex $b\in B$ has no leaf or triangle and at least three arms,
each paying at least one by~\eqref{range}. A shortest path to a root
starts with an edge to $A$ or a pure two-edge chain to a root,
either of which pays two. Thus every good junction meets its demand.
By Lemma~\ref{surplus}, in a ball of radius $20$ about almost every
junction, all junctions are good and attain equality.

In the interior of such a ball, equality at $b\in B$ requires
exactly three arms, two of which pay one. By~\eqref{range},
these two must be two-edge chains to $A$ or three-edge chains
to roots. The former give strict surplus at their other ends.
Hence both go to roots in three edges, and the roots are distinct
since a common end would give a six-cycle. By the three-step
property, $b$ needs two-step routes to both roots. Neither can
start along a three-edge chain, so both start along the sole
remaining arm. Its first neighbour is adjacent to $b$ and to both
roots, a junction in $A$ with strict surplus.

This excludes $B$ and hence supports near the centre. Consider
a chain $xaby$ whose ends in $A$ both attain equality. Let $r$
be the root of $x$. The unique nearest root of $a$ is $r$.
The three-step path cannot go through $x$, which has no two-step
path to $r$. It must therefore be $abyr$. A witness from $a$ to
$y$ cannot begin with $ab$, since it would end too soon. It must
start with $ax$, leaving four steps from $x$ to $y$ avoiding $a,b$.
Using the other three-edge chain at either end would require an edge
within $A$ at the opposite end. Both root edges are therefore forced,
repeating $r$. This contradiction proves the proposition.
\end{proof}

\section*{Funding}
\addcontentsline{toc}{section}{Funding}
This research did not receive any specific grant from funding agencies
in the public, commercial, or not-for-profit sectors.

\section*{Declaration of competing interest}
\addcontentsline{toc}{section}{Declaration of competing interest}
The authors declare that they have no competing interests.

\section*{Data availability}
\addcontentsline{toc}{section}{Data availability}
No external data are needed for the proofs. The construction
and the local counting arguments are given in the article.

\section*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}
\addcontentsline{toc}{section}{Declaration of generative AI use}
OpenAI's Codex was used to assist with the development and
checking of mathematical arguments, the search for constructions,
exploratory computations, the checking of references and the
preparation of the English text and \LaTeX{} source.

\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\small
\setlength{\bibsep}{3pt plus 1pt minus 1pt}

\endgroup

\end{document}